\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,enumitem,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Qrat}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\RE}{\mathrm{RE}}
\newcommand{\coRE}{\mathrm{coRE}}
\newcommand{\ordD}{\succeq_D^{\mathrm c}}
\newcommand{\ordS}{\succeq_{\mathrm{SLD}}^{\mathrm c}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\CalC}{\mathcal C}
\newcommand{\er}[2]{\mathcal E_{#1,#2}}
\newcommand{\Ic}{I_{\mathrm c}}
\newcommand{\PI}{\operatorname{PI}}
\newcommand{\Df}{D_{\rightarrow}}
\newcommand{\Kf}{K_{\rightarrow}}
\newcommand{\Dt}{D_{\leftrightarrow}}
\newcommand{\Kt}{K_{\leftrightarrow}}
\hypersetup{pdftitle={From complete channel order to capacity and one-way distillation},pdfauthor={}}
\title{From complete channel order to capacity\par and one-way distillation\thanks{The new results and proofs were discovered and developed by AI systems. Harjas Sandhu serves solely as the contact person. Independent specialist review and priority assessment are pending.}}
\author{\small Contact: Harjas Sandhu\\[2pt]
\small\href{mailto:harjas.sandhu@student.uq.edu.au}{\texttt{harjas.sandhu@student.uq.edu.au}}}
\date{11 October 2026}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
A flagged channel with a four-dimensional auxiliary input turns every
failed complete information comparison into positive private and quantum
capacity. This transfers complete-order undecidability to exact-zero
capacity and one-way distillation, even under any prescribed two-way
distillation lower bound. All reference transmission and activation use
the constructed channel itself.
\end{abstract}

\section{Introduction}
Complete information comparison permits an experimenter to keep a
quantum reference correlated with a channel input. Communication does
not give the receiver such a reference for free. An information advantage
visible on a large joint system may disappear when the receiver sees
only the channel output. Turning a failed comparison into a positive
communication rate therefore requires a way to send the witness itself.

Our construction does this with a fixed four-dimensional auxiliary
input. A fair branch flag routes that input either to the receiver or
to the environment, while selecting complementary outputs of the source
channels. Further uses distribute an arbitrarily large, but finite,
reference in quantum shares. The difficulty is not just recovering it:
unsuccessful routing patterns could overwhelm a small information
advantage. We distribute a classical key as well, arranging that it
usually becomes available only after enough quantum shares have arrived.
All other patterns in which the key is hidden contribute exactly zero.
This produces a finite block with positive private information.

The same channel contains a qubit half erasure. Although half erasure
alone has zero quantum capacity, the Smith--Yard identity converts a
finite private advantage into positive coherent information when an
appropriate finite helper is supplied. We realize that helper from
further copies of the constructed channel. Thus the entire argument
uses ordinary unassisted communication through one memoryless channel.
Passing to its Choi state then transfers positivity to one-way
entanglement and key distillation.

Every step preserves \emph{strict positivity}, with its actual resource
cost charged. The witnessing reference, blocklength and positive rate
depend on the source channels. The resulting undecidability is exact
zero versus positive capacity; it does not supply a uniform positive
rate gap or an obstruction to additive capacity approximation.

\subsection{The channel and the main theorem}
All spaces are finite dimensional. A channel is a completely positive
trace-preserving linear map. For a Stinespring isometry $V:A\to B\otimes E$,
its receiver and complementary channels are
\[
 L(\rho)=\Tr_E V\rho V^*,\qquad
 L^c(\rho)=\Tr_B V\rho V^*.
\]
We always use genuine complements of this form; enlarging an output by
an isometry does not change any comparison or capacity below.
A pure-state symbol without a ket also denotes its rank-one projector.

Let $M,N$ have common input $A$. We write $N\ordD M$ when
\begin{equation}\label{eq:complete-order}
 D\bigl((N\otimes\id_R)(\alpha)\Vert(N\otimes\id_R)(\beta)\bigr)
 \ge
 D\bigl((M\otimes\id_R)(\alpha)\Vert(M\otimes\id_R)(\beta)\bigr)
\end{equation}
for every finite reference $R$ and all states $\alpha,\beta$ on $A\otimes R$.
Here $D(\rho\Vert\sigma)=\Tr\rho(\log_2\rho-\log_2\sigma)$, with value
$+\infty$ outside support inclusion. The reference is untouched, but
$\alpha_R$ and $\beta_R$ need not be equal. No uniform bound is placed
on $\dim R$.

For an integer $z\ge4$, take an auxiliary input $Z=\C^z$.
The channel chooses a fair branch independently of its input. In one
branch $Z$ goes to Eve, and in the other it goes to Bob, as shown in
Figure~\ref{fig:routing}. Both parties receive the branch flag; the
sender cannot choose it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 route/.style={draw,rounded corners=2pt,inner sep=6pt,align=left,
                text width=7.6cm}]
 \node[draw,inner sep=7pt] (in) at (0,0) {$A,Z$};
 \node[route] (zero) at (6,0.85)
   {Bob receives $M(A)$\\Eve receives $M^c(A)$ and $Z$};
 \node[route] (one) at (6,-0.85)
   {Bob receives $N^c(A)$ and $Z$\\Eve receives $N(A)$};
 \draw[thick] (in.east) -- (1.2,0);
 \fill (1.2,0) circle (1.2pt);
 \draw[->,thick] (1.2,0) -- (1.2,0.85) -- node[above] {$b=0$} (zero.west);
 \draw[->,thick] (1.2,0) -- (1.2,-0.85) -- node[below] {$b=1$} (one.west);
\end{tikzpicture}
\caption{One use of the compiler. The common flag records which
Stinespring branch was used. The auxiliary input reaches exactly one
party; with $A$ fixed and its outputs discarded, this is half erasure.}
\label{fig:routing}
\end{figure}

In formulas, the receiver and environmental channels are
\begin{align}
 \CalC_z(\rho_{AZ})
 &=\tfrac12M(\Tr_Z\rho)
   \oplus\tfrac12(N^c\otimes\id_Z)(\rho),\label{eq:compiler}\\
 \CalC_z^c(\rho_{AZ})
 &=\tfrac12(M^c\otimes\id_Z)(\rho)
   \oplus\tfrac12N(\Tr_Z\rho).\label{eq:compiler-complement}
\end{align}
The orthogonal direct sums carry the flags. Section~\ref{sec:comparison}
verifies that these are genuine complementary marginals.

\begin{theorem}[Universal channel-order compiler]\label{thm:compiler}
For every finite common-input pair $M,N$ and every integer $z\ge4$,
\begin{equation}\label{eq:compiler-equivalence}
 N\ordD M
 \quad\Longleftrightarrow\quad P(\CalC_z)=0
 \quad\Longleftrightarrow\quad Q(\CalC_z)=0.
\end{equation}
If $M,N$ have rational-complex Choi matrices, suitable complements and
the Choi matrix of $\CalC_z$ can be computed exactly over
$\Qrat+i\Qrat$. Its input dimension is $z\dim A$.
\end{theorem}

Here $Q$ and $P$ are the ordinary, unassisted quantum and private classical
capacities. For an ensemble $\{p_x,\rho_x\}$ and average
$\bar\rho=\sum_xp_x\rho_x$, write
\[
 \chi(X:B)=S(\bar\rho_B)-\sum_xp_xS(\rho_x^B),\qquad
 \Ic(L,\rho)=S(L(\rho))-S(L^c(\rho)),
\]
where $S(\rho)=-\Tr\rho\log_2\rho$. The coding theorems give
\begin{align}
 P(L)&=\sup_{n\ge1}\frac1n
 \sup_{\{p_x,\rho_x\}}
 \bigl[\chi(X:B^n)-\chi(X:E^n)\bigr],\label{eq:private-capacity}\\
 Q(L)&=\sup_{n\ge1}\frac1n\max_\rho
 \Ic(L^{\otimes n},\rho).\label{eq:quantum-capacity}
\end{align}
The ensemble and state in these formulas are inputs to the full block,
and may be entangled across its uses. The formulas include mixed ensemble
letters. Both capacities are nonnegative. Moreover $Q\le P$: a spectral
pure-state ensemble of $\rho$ has private information
$\Ic(L,\rho)$. We use these established coding theorems in the form
proved by Devetak~\cite{devetak}.

The proof has a short zero direction and a constructive positive
direction. If $N\ordD M$, complement reversal makes Eve at least as
informative as Bob in the two branch comparisons; tensorization then
excludes private information at every blocklength. If the order fails,
Section~\ref{sec:positive} sends a split-key witness and obtains positive
private information. Section~\ref{sec:quantum} turns that witness into
positive coherent information using only the embedded half erasure.

\subsection{Exact-zero classification and distillation}
The companion paper~\cite{orderpaper} proves the complete-order
equivalence, complement reversal, and effective order-hardness theorem
restated in Section~\ref{sec:comparison}. Combining that theorem with our
compiler gives the following classification.

\begin{theorem}[Capacity and one-way distillation]\label{thm:classification}
On valid finite rational-complex channel descriptions, the sets
\[
 \{L:Q(L)>0\},\qquad \{L:P(L)>0\}
\]
are $\RE$-complete under computable many-one reductions; their exact-zero
sets are $\coRE$-complete. On valid finite rational-complex bipartite
states, the same classifications hold for positive and zero
Alice-to-Bob distillable entanglement $\Df$ and distillable key $\Kf$.

For every prescribed rational $r>0$, the state hardness reductions can
be chosen to satisfy simultaneously
\begin{equation}\label{eq:state-promise}
 \omega_A=I_A/\dim A,
 \qquad \Kt(\omega)\ge\Dt(\omega)\ge r.
\end{equation}
Channel and state dimensions vary with the instance.
\end{theorem}

The state result follows from a general channel--state connection, proved
in Section~\ref{sec:distillation}. If
$J_L=(\id\otimes L)(\Phi_d)$ is the normalized Choi state of a channel
with $d$-dimensional input, then
\begin{align}
 \Df(J_L)&\le Q(L),&
 \Df(J_L)>0&\ \Longleftrightarrow\ Q(L)>0,\label{eq:choi-quantum-intro}\\
 \Kf(J_L)&\le P(L),&
 \Kf(J_L)>0&\ \Longleftrightarrow\ P(L)>0.\label{eq:choi-private-intro}
\end{align}
These are positivity equivalences, not equalities of rates. The successful
filter that prepares a desired channel input from the Choi state may be
very unlikely. Our proof accounts for that probability explicitly.

The two-way promise in~\eqref{eq:state-promise} highlights the role of
communication direction. Every compiled Choi state contains an erasure
state from which Bob can identify useful entanglement. A backward
announcement of the successful positions gives a uniform positive
two-way rate. The one-way task does not allow that announcement.

\subsection{Relation to prior work}
Receiver--environment comparisons have long connected channel orders
with private and quantum capacities~\cite{watanabe,hrf,hircheleditzky}.
The complete relative-entropy/Holevo equivalence and tensorization are
part of this established framework~\cite{hrf}. Hirche's recent estimation
approach gives a coherent-qubit passage from complete measured
$\chi^2$ comparison to complete relative entropy~\cite{hirche}; the
reverse implication and complement anti-isomorphism used here are proved
in the companion paper~\cite{orderpaper}.

Our private-to-quantum step is the finite Smith--Yard activation
identity~\cite{smithyard}. Its symmetric-side-channel interpretation
appears in~\cite{smithside,brandaooppenheim}. The new issue here is to
realize the required helper from further copies of the target channel,
with no auxiliary communication resource. We use standard stabilizer
erasure correction~\cite{gottesman,knilllaflamme} and binary coset
secrecy~\cite{ozarowwyner}. Their short finite counting arguments are
included because exact hiding and exact recovery are central to the
proof. Recent incapacity and activation constructions
\cite{zhuwang,privateactivation} show why zero capacity alone must not be
confused with complete environmental dominance.

The Choi bridges combine ensemble steering, in the sense of
Hughston, Jozsa and Wootters~\cite{hjw}, with the one-way coding
theorems of Devetak and Winter~\cite[Theorems 8 and 13]{dw}.
Postselected Choi coherent information is studied explicitly
in~\cite{ahmedsmithwu}. The upper bound $\Df(J_L)\le Q(L)$ appears
in Bennett et al.~\cite[Eq.\ (53)]{bdsw}; the private converse uses
the transcript-averaging argument in Devetak's equivalence of private
transmission and forward-public key generation~\cite[Section 3]{devetak}.
We include the elementary steering and averaging proofs because their
success probabilities explain why positivity transfers while rates
need not agree.

Finally, arbitrarily long superadditivity~\cite{cubitt,elkoussstrelchuk},
noncomputability for channels with memory~\cite{elkoussperez}, and
hardness for succinct quantum channels or restricted assisted zero-error
models~\cite{bhattacharyya} concern different questions. Here the channels
are memoryless, explicitly described by rational matrices, and the
capacities use ordinary vanishing error without assistance. The hardness
conclusion inherits the complete-order reduction of~\cite{orderpaper},
whose public starting point is $\mathrm{MIP}^*=\RE$~\cite{mip}.

\section{Complete comparison and its capacity consequence}\label{sec:comparison}
Relative entropy is convenient for stating an order, but communication
is expressed in terms of ensembles. The Holevo formulation connects the
two and explains why the comparison must be complete: in a many-use
code, the other inputs and outputs serve as references during each
one-factor replacement.

\begin{lemma}[Holevo form of complete comparison]\label{lem:holevo}
$N\ordD M$ holds if and only if
\begin{equation}\label{eq:holevo-order}
 \chi(X:NR)\ge\chi(X:MR)
\end{equation}
for every finite ensemble on $AR$ and every finite reference $R$.
A failure has a strict binary-ensemble witness. Complete comparison
tensorizes, including for entangled inputs.
\end{lemma}
\begin{proof}
The identity
\[
 \chi(X:LR)=\sum_xp_xD(L_R(\rho_x)\Vert L_R(\bar\rho)),
 \qquad L_R=L\otimes\id_R,
\]
gives the forward implication. For the converse, fix a faithful
denominator $\beta$ and use the binary ensemble
$\{t,\alpha;1-t,\beta\}$. As $t\downarrow0$,
\[
 t^{-1}\chi(\{t,\alpha;1-t,\beta\}:LR)
 \longrightarrow D(L_R(\alpha)\Vert L_R(\beta)).
\]
A strict relative-entropy violation therefore gives a strict binary
Holevo violation for small enough $t$. For a nonfaithful $\beta$, first
replace it by $(1-\epsilon)\beta+\epsilon\pi$ with $\pi$ faithful.
The supported relative-entropy limit preserves every strict violation,
including one with infinite larger divergence. This proves the converse
and the binary assertion.

For tensorization, replace one channel factor at a time in the Holevo
quantity. At each replacement all other inputs, together with outputs
already produced, form the untouched reference. Inequality
\eqref{eq:holevo-order} applies at that step; summing the steps proves
the product comparison. This is the standard complete less-noisy
argument~\cite[Proposition 2.3 and Lemma 3.1]{hrf}.
\end{proof}

The following theorem records the precise mathematical input from the
companion paper. Its first part is the only nonstandard order property
used by the universal compiler; its second part is needed only for
undecidability.

\begin{theorem}[Complete-order duality and hardness
\cite{orderpaper}]\label{thm:order-input}
For finite channels $M,N$ with the same input and genuine complements,
\begin{equation}\label{eq:complement-order}
 N\ordD M\quad\Longleftrightarrow\quad M^c\ordD N^c.
\end{equation}
There is a total computable map from a Turing machine $T$, with its
input incorporated, to rational-complex common-input channels $M_T,N_T$
such that
\begin{equation}\label{eq:order-hardness}
 T\text{ does not halt}\quad\Longleftrightarrow\quad N_T\ordD M_T.
\end{equation}
Consequently complete comparison of rational channels is
$\coRE$-complete.
\end{theorem}

The reference convention is exactly that of~\eqref{eq:complete-order}:
the two marginals may differ. Complement reversal follows by identifying
complete relative-entropy and SLD orders and applying a common
purification identity. Appendix~\ref{app:duality} includes the supported
purification proof. The full equivalence of metrics and the nonlocal-game
reduction~\eqref{eq:order-hardness} are proved in the companion.

The routing has been chosen so that Bob's excess information splits
into two complete-order differences. One compares $M$ with $N$ after
discarding $Z$; the other compares $N^c$ with $M^c$ while retaining $Z$.
Complement reversal gives both differences the same sign.

\begin{proposition}[The zero direction]\label{prop:zero}
Equations~\eqref{eq:compiler}--\eqref{eq:compiler-complement} are
complementary marginals of one physical channel. If $N\ordD M$, then
$\CalC_z^c\ordD\CalC_z$ and $P(\CalC_z)=Q(\CalC_z)=0$.
\end{proposition}
\begin{proof}
In branch zero apply a Stinespring isometry of $M$ and route $Z$ to
Eve. In branch one apply one of $N$, interchange its receiver and
environment outputs, and route $Z$ to Bob. Place the two branches in
orthogonal subspaces at both outputs. The balanced sum of the two
branch isometries is an isometry; both partial traces remove the cross
terms and give the displayed channels.

For any ensemble on $AZR$, the branch probabilities are independent
of its label. Holevo information therefore averages over the branches:
\begin{align*}
 &\chi(X:\CalC_zR)-\chi(X:\CalC_z^cR)\\
 &\quad=\tfrac12\bigl[\chi(X:MR)-\chi(X:NR)\bigr]
 +\tfrac12\bigl[\chi(X:N^cZR)-\chi(X:M^cZR)\bigr]\le0.
\end{align*}
The first comparison uses the marginal after tracing out $Z$; the second
retains $Z$ as part of the reference and uses
\eqref{eq:complement-order}. Lemma~\ref{lem:holevo} gives complete
environmental dominance. Its tensorization excludes positive private
information at every blocklength, so~\eqref{eq:private-capacity} gives
$P=0$, and $Q\le P$ gives $Q=0$.
\end{proof}

\section{Sending the reference and unlocking the witness}\label{sec:positive}
Suppose $N\not\ordD M$. Complement reversal and
Lemma~\ref{lem:holevo} give a finite binary ensemble
\begin{equation}\label{eq:witness}
 \{p_x,\rho_x^{AR}\}_{x\in\F_2},
 \qquad
 \delta=\chi(X:N^cR)-\chi(X:M^cR)>0.
\end{equation}
Since the label is binary, $0<\delta\le1$. The advantage is available
on the joint output and $R$, so the reference is part of the resource
that must reach the receiver. Fix the witness and embed $R$ into
$k=\lceil\log_2\dim R\rceil$ qubits, allowing $k=0$.

Take $z=4$ and write $Z=q\otimes c$, two qubits. One active slot
carries $A$ and one classical key share. Further slots carry quantum
shares of $R$ through $q$ and classical shares of a second key bit
through $c$. A slot routes its two shares together. We shall place
the classical revelation threshold slightly above the quantum recovery
threshold, so that a party lacking a usable reference usually lacks
the key as well. The logical size $k$ is fixed throughout this coding
argument; only the number of helper slots grows.

\subsection{A split key removes the unwanted terms}
Let $U$ be the uniform message bit. The elementary masked ensemble
\[
 \sigma_u^{ARK}
 =\sum_xp_x\rho_x^{AR}\otimes|x+u\rangle\langle x+u|_K
\]
has $AR$ marginal independent of $u$. With the key present, a block
entropy calculation gives, for every channel $L$ on $A$,
\begin{equation}\label{eq:mask-formula}
 \chi(U:LRK)=1-H(p)+\chi(X:LR).
\end{equation}
Here $H(p)=-\sum_xp_x\log_2p_x$. The average key is uniform and
independent of the average $LR$
state, while each letter has entropy
$H(p)+\sum_xp_xS(L_R(\rho_x))$. The bias term $1-H(p)$ is harmless
because it cancels between the two channels.

A single key would be insufficient: it would leave the party on the
wrong active branch in the information balance. We want one share tied
to the active branch and another tied to recovery of the reference.
Neither share alone should reveal anything, even jointly with $AR$.
Split the mask into two shares. Choose an independent uniform
bit $v$ and set $K_0=v$, $K_1=x+u+v$, with addition in $\F_2$:
\begin{equation}\label{eq:split-key}
 \tau_u
 =\sum_{x,v}\frac{p_x}{2}\rho_x^{AR}
       \otimes|v\rangle\langle v|_{K_0}
       \otimes|x+u+v\rangle\langle x+u+v|_{K_1}.
\end{equation}
Either key share alone hides the message even from someone holding all
of $AR$:
\begin{equation}\label{eq:split-hiding}
 \tau_u^{ARK_j}=\bar\rho^{AR}\otimes I_{K_j}/2
 \qquad(j=0,1).
\end{equation}
When both shares are present, relabeling them as $(K_0,K_0+K_1)$
leaves the original mask and independent uniform junk. Thus
\begin{equation}\label{eq:both-keys}
 \chi(U:LRK_0K_1)=1-H(p)+\chi(X:LR).
\end{equation}
The first share will select the party that can see the message on
the active branch. The second will select the helper masks on which
we can use the reference.

\paragraph{A Bell-state example.}
Take $N^c=\id$ and let $M^c=\Delta$ dephase a qubit in the computational
basis. Use the equiprobable letters
\[
 |\phi_x\rangle_{AR}
 =\frac{|00\rangle+(-1)^x|11\rangle}{\sqrt2},\qquad x\in\F_2.
\]
Their $A$ marginals are identical, so $A$ alone carries no label
information. With $R$ present the identity output distinguishes the
two Bell states perfectly, whereas
\[
 (\Delta\otimes\id_R)(\phi_x)
 =\tfrac12|00\rangle\langle00|+\tfrac12|11\rangle\langle11|
\]
is independent of $x$. Hence $\delta=1$.
Given both shares $K_0=v$, $K_1=x+u+v$, the identity receiver measures
the Bell label $x$ and reads $u=x+K_0+K_1$. With either share missing,
the remaining uniform pad hides $u$. With both shares but no reference,
the identical $A$ marginals still hide it. Even with the reference and
both shares, the dephased output has no message information.

Here one helper slot suffices: send $R$ and $K_1$ directly through its
$Z$ input, fixing its $A$ input pure. There are four equiprobable active
and helper branch patterns. In pattern $(1,1)$ Bob obtains one message
bit and Eve obtains none. In $(0,0)$ Eve receives both shares and $R$,
but dephasing has erased the Bell label. The other two patterns split
the key between the parties, so both learn nothing. The two-slot block
therefore has private information $1/4$ bit, giving
$P(\CalC_4)\geq1/8$ bit per use for this channel pair.

Return to the arbitrary witness~\eqref{eq:witness}. Use one active slot
and $n$ helper slots as follows. The active $A$
contains the $A$ part of~\eqref{eq:split-key}, its $c$ contains $K_0$,
and its $q$ is fixed pure. Isometrically encode $R$ into $n$ qubit
shares and classically encode $K_1$ into $n$ binary shares. Helper $i$
contains these shares in $q_i,c_i$; its $A_i$ is fixed pure. All
preparation is sender-side, before any route flags are generated.

Let $S\subseteq[n]$ be the helper slots whose $Z$ reaches Bob. Every
mask has probability $2^{-n}$; Eve receives the complementary shares.
Write $Q_S,C_S$ for the raw quantum and classical shares. Conditioned
on the route flags, the fixed-input helper payloads are independent
ancillary states and do not affect the information.

On active branch one, Bob receives $N^c(A)K_0$, whereas Eve lacks
$K_0$ and has zero $U$-information by~\eqref{eq:split-hiding}. On branch
zero, Eve receives $M^c(A)K_0$, whereas Bob's state is independent of
$U$. Pairing the second branch's mask with its complement gives the
exact ordinary private information of the block:
\begin{equation}\label{eq:raw-private}
 \PI_n=\frac12\,\mathbb E_S\,b(S),\qquad
 b(S)=\chi(U:N^c(A)Q_SK_0C_S)
       -\chi(U:M^c(A)Q_SK_0C_S).
\end{equation}
The equality uses the symmetry of the physical mask distribution:
$S$ and its complement have the same probability. Thus the two
comparisons contain the same \emph{raw} survivor channel. No decoding
or postselection has entered this private-information identity.

There are now two exact secrecy mechanisms. A party missing $K_0$
learns nothing, regardless of its quantum shares. If $C_S$ hides $K_1$
jointly with all correlated systems, even the party holding $K_0$ learns
nothing. The only dangerous masks reveal $K_1$ without permitting
recovery of $R$. We cannot exclude every such mask; instead we make
their total probability small enough that their possible loss is
outweighed by the good masks' advantage.

\subsection{Two elementary sharing codes}
The classical code is a random binary coset code. Choose a matrix
$G\in\F_2^{n\times r}$ and vector $g\in\F_2^n$, and let $T$ be $r$
independent uniform random bits. Encode
\begin{equation}\label{eq:coset-code}
 C=GT+gK_1.
\end{equation}
For a mask $S$, the conditional distributions are uniform on the two
cosets $\im G_S$ and $g_S+\im G_S$. Consequently they are either
identical or disjoint: that mask hides the key exactly or reveals it
exactly. This all-or-nothing statement is useful here in a way that
small average leakage alone would not be.

\begin{lemma}[Binary shares]\label{lem:binary-shares}
If $g_S\in\im G_S$, then $C_S$ is independent of $K_1$. If
$g_S\notin\im G_S$, an invertible classical relabeling makes $C_S$
equal to $K_1$ together with independent uniform junk. For independently
uniform $G,g$ and $s=|S|$,
\begin{align}
 \Pr_{\mathrm{codes}}[\text{key revealed}\mid |S|=s]
 &\le2^{s-r}\qquad(s\le r),\label{eq:small-key}\\
 \Pr_{\mathrm{codes}}[\text{key hidden}\mid |S|=s]
 &\le2^{r+1-s}\qquad(s\ge r+1).\label{eq:large-key}
\end{align}
\end{lemma}
\begin{proof}
In the disjoint-coset case choose a linear functional vanishing on
$\im G_S$ and taking value one on $g_S$, then complete it to linear
coordinates. The first coordinate is $K_1$ and the others are uniform
independently of it. In the identical-coset case the share channel is a
replacer, so the independence remains true jointly with any quantum
system correlated with $K_1$.

Full row rank of $G_S$ implies hiding. When $s\le r$, each nonzero
left-kernel candidate has probability $2^{-r}$ of annihilating $G_S$;
a union bound over fewer than $2^s$ candidates gives
\eqref{eq:small-key}. Full column rank of $[G_S\ g_S]$ implies
revelation. A union bound over its fewer than $2^{r+1}$ nonzero
right-kernel candidates gives~\eqref{eq:large-key}. This is the basic
coset-secrecy mechanism of linear wiretap coding~\cite{ozarowwyner}.
\end{proof}

The quantum code is a random stabilizer code of fixed logical size.
Recall that $n$-qubit Pauli operators modulo phase form the symplectic
space $\F_2^{2n}$. An $[[n,k]]$ stabilizer code corresponds to an
isotropic subspace $L$ of dimension $n-k$; its Pauli normalizer is
$L^\perp$, of dimension $n+k$. Apply a uniformly random Clifford to
one such code. For a lost set $T\subseteq[n]$, call the mask
\emph{good} if no nonzero Pauli vector supported on $T$ lies in
$L^\perp$. This is a sufficient certificate, not a characterization
of every correctable erasure pattern.

\begin{lemma}[Exactly reversible quantum shares]\label{lem:quantum-shares}
Every good mask permits exact recovery of the full logical input from
the surviving raw shares. For a fixed lost set of size $e$, a random
code satisfies
\begin{equation}\label{eq:quantum-failure}
 \Pr[\text{not good}]
 \le(4^e-1)\frac{2^{n+k}-1}{2^{2n}-1}
 \le2^{2e-n+k+1}.
\end{equation}
On a good mask, replacing $R$ by the surviving raw shares preserves
every joint Holevo quantity involving $R$ and arbitrary correlated
systems.
\end{lemma}
\begin{proof}
Clifford transitivity implies that every nonzero Pauli vector belongs
to the random $L^\perp$ with probability
$(2^{n+k}-1)/(2^{2n}-1)$. There are $4^e-1$ nonzero vectors supported
on the lost set. Their union bound proves the first inequality;
bounding numerator and denominator proves the second.

Every nonidentity lost-system Pauli on a good set anticommutes with
some stabilizer, so its compression to the code is zero. The lost
channel is therefore exactly $\rho\mapsto\pi_T\Tr\rho$.
To see recovery directly, expand the encoding isometry as
\[
 W|i\rangle=2^{-e/2}\sum_t|v_{i,t}\rangle_S|t\rangle_T.
\]
The lost-channel identity implies
$\langle v_{j,t'}|v_{i,t}\rangle=\delta_{ij}\delta_{tt'}$.
Hence the survivor channel has the form
\begin{equation}\label{eq:reversible-shares}
 \rho\longmapsto V(\rho\otimes\pi_T)V^*
\end{equation}
for an isometry $V$, and has a trace-preserving inverse on the logical
input. This is the exact erasure-correction condition
\cite{knilllaflamme,gottesman}. Applying data processing first to the
survivor channel and then to its recovery proves equality of the joint
Holevo quantities, including when the logical input is correlated with
$A$ or a classical label.
\end{proof}

\subsection{Synchronizing revelation and recovery}
Exact hiding and exact recovery are what make the average manageable.
We never need to estimate a small information leak on every bad
mask. The bracket in~\eqref{eq:raw-private} has just three cases:
\begin{center}
\begin{tabular}{ll}
\toprule
Mask condition & $b(S)$\\
\midrule
Classical key hidden & $0$\\
Classical key revealed, quantum mask good & $\delta$\\
Classical key revealed, quantum mask not good & at least $-1$\\
\bottomrule
\end{tabular}
\end{center}
The first row follows from exact hiding and~\eqref{eq:split-hiding}.
The second follows from reversible raw shares and~\eqref{eq:both-keys}.
The last uses $0\le\chi(U:\cdot)\le H(U)=1$.

The thresholds must satisfy two competing requirements. Revealing the
key should be rare below the quantum recovery window, yet the joint
success region must retain positive physical probability. A separation
growing like $n^{1/4}$ meets both: the coding errors decay exponentially
in that separation, while the entire window is negligible on the
binomial fluctuation scale $\sqrt n$.

Let $a_n=\lceil n^{1/4}\rceil$ and set
\begin{align}
 t_Q&=\lceil(n+k)/2\rceil+a_n,&
 r&=t_Q+a_n,&
 t_H&=r+1+a_n,\label{eq:thresholds}\\
 \epsilon_Q&=2^{1-2a_n},&
 \epsilon_K&=2^{-a_n},&
 p_H&=\Pr[\operatorname{Bin}(n,1/2)\ge t_H].\notag
\end{align}
Take $n$ large enough that all thresholds are at most $n$.
For a fixed survivor size below $t_Q$, the probability over the classical
code of revealing the key is at most $\epsilon_K$. At size at least
$t_Q$, the quantum-failure probability is at most $\epsilon_Q$. At
size at least $t_H$, the key-hiding probability is at most
$\epsilon_K$. These assertions follow directly from
Lemmas~\ref{lem:binary-shares} and~\ref{lem:quantum-shares}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[gray!9] (0,0.4) rectangle (6.9,1.65);
 \fill[blue!8] (8.2,0.4) rectangle (12,1.65);
 \draw[->,thick] (0,0) -- (12.2,0) node[right] {$s=|S|$};
 \draw (4.1,-0.12) -- (4.1,0.18) node[below=7pt] {$n/2$};
 \draw (6.9,-0.12) -- (6.9,0.4) node[below=7pt] {$t_Q$};
 \draw (7.55,-0.12) -- (7.55,0.4) node[below=7pt] {$r$};
 \draw (8.2,-0.12) -- (8.2,0.4) node[below=7pt] {$t_H$};
 \node[align=center] at (3.3,1.1) {Below $t_Q$: key revelation\\has probability at most $\epsilon_K$};
 \node[align=center] at (10.1,1.1) {Above $t_H$: both codes\\succeed with high probability};
 \draw[<->] (4.1,-0.85) -- (8.2,-0.85)
 node[midway,below] {$t_H-n/2=o(\sqrt n)$};
\end{tikzpicture}
\caption{The key threshold is placed above the quantum recovery threshold,
but all thresholds lie within $o(\sqrt n)$ of the binomial center.
The probability bounds average over codes; they are not deterministic
threshold guarantees for a fixed code. For every individual code and mask,
the key is exactly hidden or exactly revealed.}
\label{fig:window}
\end{figure}

Averaging over the independent codes and physical mask, a revealing
good mask has probability at least $p_H-\epsilon_K-\epsilon_Q$.
A revealing nongood mask has probability at most
$\epsilon_K+\epsilon_Q$: below $t_Q$ revelation is rare, and above it
quantum failure is rare. The three-case table therefore gives
\begin{equation}\label{eq:private-lower}
 \mathbb E_{\mathrm{codes}}\PI_n
 \ge\frac12\left[
       \delta(p_H-\epsilon_K-\epsilon_Q)-\epsilon_K-\epsilon_Q
       \right].
\end{equation}
Both errors vanish. Since $k$ is fixed,
$t_H-n/2=k/2+O(n^{1/4})=o(\sqrt n)$, and $p_H\to1/2$.
One elementary way to see the latter is to use symmetry and
\[
 \max_j\Pr[\operatorname{Bin}(n,1/2)=j]
 \le(\lfloor n/2\rfloor+1)^{-1/2}.
\]
For $n=2m$ the bound follows by induction from the ratio
$(2m+1)/(2m+2)$ of successive central binomial probabilities; the odd
case has no larger maximum atom. Moving the central threshold by
$o(\sqrt n)$ therefore changes the upper-half probability by $o(1)$.

The lower bound in~\eqref{eq:private-lower} tends to $\delta/4>0$.
Some finite $n$ and one fixed pair of encoders have $\PI_n>0$, whence
\begin{equation}\label{eq:positive-private-rate}
 P(\CalC_4)\ge\frac{\PI_n}{n+1}>0.
\end{equation}
The expectation selects an encoder before transmission. It does not
condition the rate on favorable route masks: every mask appears in the
actual channel block. The exact zeros below the revealing window are
what allow the small positive witness to survive averaging.

For $z>4$, embed $q\otimes c$ in any fixed four-dimensional subspace
of $Z$. The receiver channels on this subspace are isometric copies
of those just used. Thus $P(\CalC_z)>0$ as well. This completes the
private-capacity part of Theorem~\ref{thm:compiler}.

\section{An embedded half erasure converts privacy into coherence}\label{sec:quantum}
Private information is a receiver's advantage about a classical
label. Positive coherent information asks for more: the quantum
purification of the transmitted state must remain useful. The
Smith--Yard construction supplies the missing purification through
half erasure. In the two erasure branches, the label-entropy terms
cancel, leaving half the original private advantage.

The helper may have a large dimension. A single auxiliary qubit cannot
carry it, but the helper is fixed once the private witness is fixed.
Many qubit half erasures realize an exact erasure of that fixed system
with transmission probability approaching $1/2$. The logical rate of
this realization tends to zero; a finite realization is nevertheless
enough to preserve a strict coherent-information advantage.

Throughout this paper the parameter of an erasure channel is its
\emph{transmission} probability:
\begin{equation}\label{eq:erasure}
 \er d p(\rho)=p\rho\oplus(1-p)\Tr\rho\,
 |\mathrm{er}\rangle\langle\mathrm{er}|.
\end{equation}
The erasure flag is orthogonal to the transmitted input. The
quantum-capacity formula is
$Q(\er d p)=\max\{0,2p-1\}\log_2d$~\cite{erasurecapacity}.
In particular the critical value $p=1/2$ has zero quantum capacity.

\begin{proposition}[Half-erasure positivity principle]\label{prop:half-erasure}
Suppose that for some finite $b$ there are an isometric encoder
$V:\C^2\to A^{\otimes b}$ and a receiver channel $\mathcal D$ with
\begin{equation}\label{eq:embedded-erasure}
 \mathcal D\circ L^{\otimes b}\circ\operatorname{Ad}_V
 =\er2{1/2},\qquad \operatorname{Ad}_V(X)=VXV^*.
\end{equation}
Then $P(L)>0$ if and only if $Q(L)>0$.
\end{proposition}

The proposition separates two ingredients: the established activation
identity, and the realization of its helper from further uses of $L$.
The latter is necessary for a statement about unassisted capacity.

\begin{lemma}[Finite Smith--Yard identity]\label{lem:activation}
Let a finite ensemble $\{p_x,\rho_x\}$ for a channel $K$ have private
information $\eta=\chi(X:B)-\chi(X:E)>0$. Put
$d=\sum_x\rank\rho_x$. There is a fixed joint input state $\omega$,
independent of $p$, such that for every $0\leq p\leq1$,
\begin{align}
 \Ic(K\otimes\er d p,\omega)
 &=p[H(X)-\chi(X:E)]+(1-p)[\chi(X:B)-H(X)]\notag\\
 &=\frac{\eta}{2}+
 (p-\tfrac12)[2H(X)-\chi(X:B)-\chi(X:E)].
 \label{eq:activation}
\end{align}
In particular it is positive for $p$ sufficiently close to $1/2$.
\end{lemma}
\begin{proof}
Purify each $\rho_x$ to $|\psi_x\rangle_{AF_x}$, using orthogonal
auxiliary spaces of dimension $\rank\rho_x$. With
$F=\bigoplus_xF_x$, prepare
\[
 |\Psi\rangle_{R_0AF}
 =\sum_x\sqrt{p_x}|x\rangle_{R_0}|\psi_x\rangle_{AF_x}.
\]
The channel input is $\omega=\Tr_{R_0}\Psi$. When $F$ is transmitted,
$S(BF)=H(X)+\sum_xp_xS(E_x)$ and Eve has entropy $S(\bar E)$.
When $F$ is erased, Bob has entropy $S(\bar B)$ and
$S(EF)=H(X)+\sum_xp_xS(B_x)$. The input-independent branch entropy
appears at both outputs and cancels. Averaging these two cases gives
\eqref{eq:activation}. Its final bracket lies in $[0,2H(X)]$.
At $p=1/2$ the identity is exactly the finite Smith--Yard
calculation~\cite[Supporting material, Eqs.\ (S1)--(S4)]{smithyard}.
\end{proof}

\begin{lemma}[A fixed helper from qubit half erasures]\label{lem:helper}
For every fixed $d$, there are isometries
$W_m:\C^d\to(\C^2)^{\otimes m}$ and receiver channels $\mathcal D_m$
such that
\begin{equation}\label{eq:helper-exact}
 \mathcal D_m\circ\er2{1/2}^{\otimes m}\circ\operatorname{Ad}_{W_m}
 =\er d {p'_m},
 \qquad p'_m\longrightarrow\tfrac12.
\end{equation}
The codes and decoders can be found by finite search. Their logical
rate $\log_2d/m$ tends to zero.
\end{lemma}
\begin{proof}
Embed the fixed input in $k'=\lceil\log_2d\rceil$ logical qubits.
For an $[[m,k']]$ stabilizer code, consider masks with at least
\[
 t_m=\lceil(m+k')/2\rceil+\lceil m^{1/4}\rceil
\]
survivors. By Lemma~\ref{lem:quantum-shares}, the average probability
mass of nongood masks in this set, over the random code, is at most
$\epsilon_m=2^{1-2\lceil m^{1/4}\rceil}$. Some fixed code consequently
has good-mask mass $p'_m$ satisfying
\[
 p_m-\epsilon_m\le p'_m\le p_m,\qquad
 p_m=\Pr[\operatorname{Bin}(m,1/2)\ge t_m].
\]
On those good masks the receiver recovers the full logical input
exactly. On every other mask it outputs the erasure flag. These are
trace-preserving branch decoders; the flags are actual outputs, and
every mask has input-independent probability. Forgetting the mask
record therefore gives exactly~\eqref{eq:helper-exact}. The decoder
from the embedded logical space back to $\C^d$ is completed
trace-preservingly outside the embedding.

The same central-binomial estimate used above gives $p_m\to1/2$ and
thus $p'_m\to1/2$. For each stabilizer and mask the normalizer
certificate is a finite linear-algebra test. Enumerating stabilizer
codes and masks finds one with the stated rational probability bound;
no efficiency assertion is needed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:half-erasure}]
Suppose $P(L)>0$. The regularized formula supplies a finite block
$K=L^{\otimes n}$ and finite ensemble with $\eta>0$. Fix the activation
input of Lemma~\ref{lem:activation}, hence also its finite helper
dimension $d$. Lemma~\ref{lem:helper} and~\eqref{eq:embedded-erasure}
realize $\er d {p'_m}$ using $bm$ further slots of $L$ and receiver
processing. For sufficiently large finite $m$, equation
\eqref{eq:activation} is strictly positive.

The sender embeddings are isometric. Thus the purification reference
of this effective input is also a purification reference for the raw
physical input to $L^{\otimes(n+bm)}$. Coherent information equals
$-S(R_0|B)$ and cannot increase under receiver processing. The raw
block therefore has positive coherent information as well, proving
$Q(L)>0$ by~\eqref{eq:quantum-capacity}. The converse is $Q\le P$.
\end{proof}

For $\CalC_z$, fix $A$ pure and discard its branch payloads at Bob.
The auxiliary input $Z$ is then transmitted perfectly in branch one
and erased in branch zero: this is exactly $\er z {1/2}$. Restricting
to two coordinates gives~\eqref{eq:embedded-erasure} with $b=1$.
Proposition~\ref{prop:half-erasure}, together with
Section~\ref{sec:positive} and Proposition~\ref{prop:zero}, completes
the capacity equivalence in Theorem~\ref{thm:compiler}.

The order of choices matters: first fix the private witness and its
finite helper, then choose enough half-erasure slots to make
\eqref{eq:activation} positive. All helper slots count in the resulting
finite blocklength. The construction stays below transmission
probability $1/2$ and uses vanishing logical helper rate, consistently
with the no-cloning obstructions of~\cite{ahmedsmith,alhejji}.
Because the decoded helper is an exact erasure channel, its effect on
coherent information is the explicit affine expression
\eqref{eq:activation}; no separate approximation of its environment is
required.

\section{From channels to one-way distillation}\label{sec:distillation}
For a bipartite state $\omega_{AB}$, $\Df(\omega)$ is the asymptotic
rate of maximally entangled bits distillable with public messages only
from Alice to Bob. Likewise $\Kf(\omega)$ is the ordinary distillable
secret-key rate with the same communication direction. Eve holds a
purification and every public message. Alice and Bob's local ancillary
systems and discarded laboratory registers remain trusted; no initial
entanglement or key is supplied. The two-way versions are denoted
$\Dt,\Kt$.

A Choi state records the channel acting on half of a maximally
entangled pair. Its input marginal is maximally mixed, while a positive
capacity witness may require a very different input. Steering bridges
the mismatch: Alice filters her half so that the other half has the
desired input marginal. The filter can be unlikely, but its success
probability is strictly positive for every fixed finite witness. She
can announce success forward, so ordinary one-way distillation retains
a positive rate after failures are charged.

The converse uses the same identity in reverse. Each public branch of
a one-way protocol on Choi states specifies an ordinary channel input
or input ensemble. Its information cannot exceed the best block
channel information. Thus steering preserves positivity in both
directions without asserting equality of the rates.

\subsection{The standard one-way coding formulas}
For a bipartite state write
$\Ic(A\rangle B)_\omega=S(B)_\omega-S(AB)_\omega$.
The one-way coding theorems of Devetak and Winter
\cite[Theorems 8 and 13]{dw} give
\begin{align}
 \Df(\omega)
 &=\sup_{n\ge1}\frac1n
   \sup_{\{\mathcal M_t\}}\sum_t p_t
       \Ic(A'\rangle B^n)_{\omega_t},\label{eq:DW-entanglement}\\
 \Kf(\omega)
 &=\sup_{n\ge1}\frac1n
   \sup_{\{Q_{x,t}\}}
   [I(X:B^n|T)-I(X:E^n|T)].
   \label{eq:DW-key}
\end{align}
In the first line $\{\mathcal M_t\}$ is a finite Alice instrument on
$A^n$, with normalized branch states $\omega_t$ and probabilities
$p_t$. Bob receives the announced $t$. In the second line
$\{Q_{x,t}\}$ is a finite POVM on $A^n$; Alice keeps $x$ and announces
$t$. Any classical preprocessing can be folded into these effects.
The state used to evaluate Eve's information is obtained by measuring
Alice's part of a purification of $\omega^{\otimes n}$.

The optimization includes arbitrary local preprocessing. The coding
theorems supply the asymptotic statements; convexity and steering give
the finite witnesses needed below. For completeness, the usual
finite-key converse has a dimension bound involving only the key:
if an $M$-valued key has correctness error
$\epsilon$, and let $\delta$ be half the trace norm distance from a
uniform key independent of Eve and the public transcript. Then
\[
 I(X:B^n|T)-I(X:E^n|T)
 \ge(1-2\delta-\epsilon)\log_2M
 -(1+\delta)h_2\!\left(\frac{\delta}{1+\delta}\right)
 -h_2(\epsilon).
\]
Here $h_2(u)=-u\log_2u-(1-u)\log_2(1-u)$ is binary entropy, with the
continuous endpoint values. The bound follows from Fano's inequality
and conditional-entropy continuity
\cite[Lemma 2]{winter}; the continuity dimension is the key alphabet,
independently of the size of the public transcript.

\begin{lemma}[Finite one-way witnesses]\label{lem:distillation-witnesses}
For every finite bipartite state $\omega$:
\begin{enumerate}
\item $\Df(\omega)>0$ if and only if for some finite $n$ and one
nonzero Alice filter $F$ the normalized state
\[
 \tau=\frac{(F\otimes I)\omega^{\otimes n}(F^*\otimes I)}p,
 \qquad
 p=\Tr[(F\otimes I)\omega^{\otimes n}(F^*\otimes I)]>0
\]
has $\Ic(A'\rangle B^n)_\tau>0$. The filter may be chosen square on
$A^n$ and rescaled to $F^*F\le I$.
\item $\Kf(\omega)>0$ if and only if some finite $n$ and finite
POVM $\{Q_{x,t}\}$ give
$I(X:B^n|T)-I(X:E^n|T)>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
The single-Kraus refinement in~\cite[Theorem 13]{dw} preserves or
increases the instrument average in~\eqref{eq:DW-entanglement}.
A positive average therefore has a positive single-filter branch.
Its supported output dimension is at most $\dim A^n$, allowing a
square representative up to an output isometry.

Conversely, apply a physical filter independently to $n$-copy blocks
and announce success forward. Retain a deterministic number of
successes slightly below the typical fraction $p$. Insufficient
successes have probability tending to zero, and hashing on the
retained states yields
\begin{equation}\label{eq:filter-rate}
 \Df(\omega)\ge\frac p n\,\Ic(A'\rangle B^n)_\tau>0.
\end{equation}
Thus this is an ordinary rate, with failures charged. The key
assertion is exactly the finite-positive-witness content of
\eqref{eq:DW-key}; its sufficiency is conditional one-way key coding
on independently repeated blocks.
\end{proof}

\subsection{The Choi positivity bridges}
Let $L:A_0\to B$ have input dimension $d$, Stinespring isometry
$V:A_0\to BE$, and normalized Choi state
\begin{equation}\label{eq:choi}
 J_L=(\id_A\otimes L)(\Phi_d),\qquad
 |\Phi_d\rangle=d^{-1/2}\sum_{i=1}^d|i\rangle_A|i\rangle_{A_0}.
\end{equation}
The purification is $(I\otimes V)|\Phi_d\rangle$. The transpose below
always uses this fixed basis. For a positive effect $Q$, the
unnormalized conditional receiver--environment state is
\begin{equation}\label{eq:steering}
 \Tr_A[(Q\otimes I)(I\otimes V)\Phi_d(I\otimes V^*)]
 =d^{-1}VQ^TV^*.
\end{equation}
The same identity applies to blocks, with $d$ replaced by $D=d^n$.
This is ensemble steering~\cite{hjw} in the maximally entangled basis.
It gives Bob's and Eve's states simultaneously, including for mixed
input letters. The failure effect in the proof below completes any
desired scaled ensemble to the maximally mixed input marginal.

\begin{theorem}[Choi positivity and rate bounds]\label{thm:choi-bridges}
For every finite memoryless channel $L$,
\begin{align}
 \Df(J_L)&\le Q(L),&
 \Df(J_L)>0&\ \Longleftrightarrow\ Q(L)>0,\label{eq:choi-quantum}\\
 \Kf(J_L)&\le P(L),&
 \Kf(J_L)>0&\ \Longleftrightarrow\ P(L)>0.\label{eq:choi-private}
\end{align}
More precisely, if a block input $\rho$ has positive coherent
information, then
\begin{equation}\label{eq:quantitative-D}
 \Df(J_L)\ge
 \frac{\Ic(L^{\otimes n},\rho)}
      {n d^n\norm{\rho}_\infty}.
\end{equation}
If a finite ensemble with average $\rho$ has positive private
information $\Delta$ for that block, then
\begin{equation}\label{eq:quantitative-K}
 \Kf(J_L)\ge
 \frac{\Delta}{n d^n\norm{\rho}_\infty}.
\end{equation}
\end{theorem}
\begin{proof}
Set $D=d^n$ and $\lambda=\norm\rho_\infty$. Alice's filter
\[
 F=\sqrt{\rho^T}/\sqrt\lambda
\]
is a contraction. Its probability on the Choi reference is
$s=1/(D\lambda)$, and its successful prechannel vector is
\begin{equation}\label{eq:steered-vector}
 \sqrt{D\lambda}(F\otimes I)|\Phi_D\rangle
 =(I\otimes\sqrt\rho)\sum_i|i\rangle|i\rangle.
\end{equation}
This vector purifies $\rho$. Since the filter commutes with the
channel on the other side, its normalized output has coherent
information $\Ic(L^{\otimes n},\rho)$.
Equation~\eqref{eq:filter-rate} proves~\eqref{eq:quantitative-D}.
Every positive quantum capacity has such a finite block witness.

For a private ensemble $\{p_x,\rho_x\}$ with average $\rho$, use the
POVM
\begin{equation}\label{eq:private-steering-POVM}
 Q_x=p_x\rho_x^T/\lambda,\qquad Q_f=I-\rho^T/\lambda.
\end{equation}
It is positive and sums to $I$. Formula~\eqref{eq:steering} gives the
successful $BE$ ensemble
\[
 \frac{p_x}{D\lambda}\,
 V^{\otimes n}\rho_x(V^{\otimes n})^*.
\]
Its total probability is again $s=1/(D\lambda)$. Alice announces
only success or failure, using a constant private label on failure.
The conditional information difference is exactly $s\Delta$.
Equation~\eqref{eq:DW-key} proves~\eqref{eq:quantitative-K}.
In particular $P(L)>0$ implies $\Kf(J_L)>0$. We have not refined
mixed input letters into publicly revealed pure components.

For the upper entanglement bound, consider any instrument on
$J_L^{\otimes n}$. Its prechannel branch states are
\[
 \theta_t=(\mathcal M_t\otimes\id)(\Phi_D)/p_t.
\]
Each branch output is
$(\id\otimes L^{\otimes n})(\theta_t)$.
Decomposing $\theta_t$ into pure joint reference--input states and
using convexity shows that its coherent information is at most
$Q^{(1)}(L^{\otimes n})=\max_\rho\Ic(L^{\otimes n},\rho)$.
Each pure component purifies its channel-input marginal, which may
be mixed. Hence every instrument average in
\eqref{eq:DW-entanglement} is bounded by this same quantity.
Regularization proves $\Df(J_L)\le Q(L)$.

For the key upper bound, let $\{Q_{x,t}\}$ be any POVM on the block
Choi reference. For every outcome of positive probability put
\begin{equation}\label{eq:reverse-steering}
 p_{x,t}=\Tr Q_{x,t}/D,\qquad
 \rho_{x,t}=Q_{x,t}^T/\Tr Q_{x,t}.
\end{equation}
By~\eqref{eq:steering}, each conditional ensemble
$\{p(x|t),\rho_{x,t}\}_x$ is a valid ordinary block input ensemble,
with exactly the same Bob and Eve states. If its private-information
gap is $\Delta_t$, then
\begin{equation}\label{eq:public-branch-average}
 I(X:B^n|T)-I(X:E^n|T)
 =\sum_t p_t\Delta_t
 \le P^{(1)}(L^{\otimes n}).
\end{equation}
Regularization gives $\Kf(J_L)\le P(L)$. If the average is positive,
one can fix a positive branch $t$ in the code design and use its
ensemble directly; no transcript must be transmitted through a free
side channel. This is the same transcript-averaging principle used
in the standard private-transmission/key-generation converse
\cite[Section 2]{devetak}. The two upper bounds finish the positivity
equivalences.
\end{proof}

The probability $1/(d^n\norm\rho_\infty)$ expresses the price of
changing a maximally mixed input into the desired one. It is one when
$\rho=I/d^n$, and $d^{-n}$ for a pure input. This gives a concrete
reason for the distinction between positivity and equality of rates.
For key distillation, mixed letters remain mixed: Alice's trusted
measurement residual stays in her laboratory, as required by the
resource convention stated above.

\subsection{Uniform two-way entanglement in every compiled state}
The universal compiler gives a particularly strong separation of
one-way and two-way tasks. Its normalized Choi input is the product
$\Phi_{\dim A}\otimes\Phi_z$. More explicitly its two Bob branches are
\[
 J_{\CalC_z}
 =\tfrac12 J_M\otimes\frac{I_{Z'}}z
 \ \oplus\ \tfrac12 J_{N^c}\otimes\Phi_{Z'Z},
\]
where the direct sum is on Bob and $Z'$ is Alice's auxiliary reference.
Alice traces out the reference of $A$.
Bob discards the $M$ or $N^c$ payload and keeps the transmitted $Z$
or an erasure flag, according to his branch. These local channels
produce exactly
\begin{equation}\label{eq:erasure-choi}
 J_{\er z {1/2}}
 =\tfrac12\Phi_z+\tfrac12\frac{I_z}{z}
                \otimes|\mathrm{er}\rangle\langle\mathrm{er}|.
\end{equation}
Bob can announce the successful positions backward. Each surviving
pair is maximally entangled of dimension $z$, and their typical
fraction is $1/2$. Consequently
\begin{equation}\label{eq:twoway-rate}
 \Kt(J_{\CalC_z})\ge\Dt(J_{\CalC_z})
 \ge\tfrac12\log_2z.
\end{equation}
For $z=4$ the bound is already one ebit per copy, without adding a
separate erasure factor. The full Alice marginal is exactly
$I/(z\dim A)$. Taking $z$ to be a sufficiently large fixed power of
two gives any prescribed fixed lower bound in
\eqref{eq:state-promise}. The backward announcement is used solely
for this two-way bound, never in the one-way bridges or unassisted
channel codes.

\section{Effective descriptions and exact-zero classification}\label{sec:effectivity}
The channel itself is computable without finding a violating
reference, sharing code, or positive-capacity block. Those objects
enter only the proof of its behavior. This separation is what allows
the compiler to transfer an undecidable comparison.

\subsection{Rational complements and the compiler map}
A rational-complex description means that every matrix entry has
rational real and imaginary parts, given exactly. Validity of a
finite Choi description is decidable: Hermiticity, positivity, and
the partial-trace identity are exact rational conditions. We work
throughout on this valid-description domain.

\begin{lemma}[Exact rational complements]\label{lem:rational-complement}
Every positive semidefinite rational-complex matrix has an effectively
computable rational-complex Gram factor if redundant columns are
allowed. Hence every rational-complex channel has a computable
rational-complex Kraus family and a rational-complex complement.
\end{lemma}
\begin{proof}
Rational Hermitian $LDL^*$ elimination, with permutation pivots when
needed, writes the matrix as $\sum_jq_jv_jv_j^*$, where $q_j>0$ is
rational and $v_j$ is rational complex. A zero diagonal in a positive
semidefinite remainder has zero row and column and is omitted.
Write $q_j=a_j/b_j$ with positive integers $a_j,b_j$ and enumerate a
four-square representation
$a_jb_j=\sum_{t=1}^4z_{jt}^2$.
Lagrange's theorem guarantees termination, and
\[
 q_jv_jv_j^*
 =\sum_{t=1}^4[(z_{jt}/b_j)v_j][(z_{jt}/b_j)v_j]^*.
\]
These are rational Gram columns.

Apply this construction to the unnormalized Choi matrix.
Unvectorizing its Gram columns gives rational Kraus matrices $K_i$,
with $\sum_iK_i^*K_i=I$, by the Choi correspondence~\cite{choi}.
The isometry $V=\sum_iK_i\otimes|i\rangle$ has rational entries and
its complement has rational coefficients
\[
 (L^c(X))_{ij}=\Tr(K_iXK_j^*).
\]
All steps are finite and effective; minimal Kraus rank is unnecessary.
\end{proof}

Let $a=\dim A$, let $b_M,b_N$ be the original output dimensions, and
let $e_M,e_N$ be the chosen Kraus-index dimensions. The compiler has
\begin{equation}\label{eq:target-dimensions}
 \dim A_{\CalC_z}=za,\qquad
 \dim B_{\CalC_z}=b_M+ze_N,\qquad
 \dim E_{\CalC_z}=ze_M+b_N.
\end{equation}
Its two direct-sum linear maps have rational coefficients by
Lemma~\ref{lem:rational-complement}. The $1/\sqrt2$ amplitudes in a
balanced Stinespring dilation disappear upon either partial trace;
they do not introduce irrational Choi entries. This proves the
effective-description assertion of Theorem~\ref{thm:compiler}.

\subsection{Finite positive witnesses are enumerable}
We give the semidecision arguments explicitly, since undecidability
alone does not identify the precise arithmetical classification.
A semidecision for positivity halts on every positive instance and
never accepts a zero one; it need not halt on zero instances.

For a channel, enumerate all blocklengths and rational input states,
for example the dense family
$GG^*/\Tr(GG^*)$ for nonzero rational-complex matrices $G$.
Using the rational complement above, compute certified intervals for
the resulting coherent information, and accept when a lower bound is
strictly positive. Finite-dimensional entropy is computable also at
zero eigenvalues: $-x\log_2x$ has an effective continuous extension
there. Dovetailing all candidates and precision levels gives a sound
search. Density, continuity, and~\eqref{eq:quantum-capacity} make it
complete for $Q>0$. For $P>0$, also enumerate finite ensemble sizes
and rational probabilities, and use~\eqref{eq:private-capacity}.
No bound on the witnessing blocklength is needed.

For a rational bipartite state, enumerate blocklengths and rational
square Alice filters. Compute their unnormalized output and its
probability exactly; skip zero-probability candidates. A nonzero
filter can be rescaled by a sufficiently small positive rational to
be a contraction without changing its normalized output. Search for
a certified positive coherent information. The first part of
Lemma~\ref{lem:distillation-witnesses} makes this sound and complete:
a positive real filter can be rationally approximated while keeping
both its probability and strict information gap positive.

For key, enumerate blocklengths, finite classical alphabets, and
rational-complex POVMs $\{Q_{x,t}\}$. Positivity and exact sum to $I$
are decidable. Compute a purification of the input state by
vectorizing its positive square root; the entries need only be
computable, not rational. Search certified entropy intervals for a
positive conditional information difference in
\eqref{eq:DW-key}.

Rational POVMs suffice for completeness. Given a positive witness
with $m$ outcomes, first replace its effects by
$Q_j^{(\eta)}=(1-\eta)Q_j+\eta I/m$ for small $\eta>0$.
Every effect becomes strictly positive, while continuity preserves
the gap. Approximate the first $m-1$ effects by rational Hermitian
matrices and set the last to $I$ minus their sum. A sufficiently
accurate approximation preserves positivity of all effects and the
gap. Thus each of the four positivity sets in
Theorem~\ref{thm:classification} belongs to $\RE$ independently of
the hardness reduction.

\subsection{The reductions and the two-way promise}
Apply~\eqref{eq:order-hardness} to a Turing machine $T$ and compute
$L_T=\CalC_z(M_T,N_T)$, with any fixed integer $z\ge4$. The universal
equivalence gives the simultaneous dichotomy
\begin{equation}\label{eq:capacity-dichotomy}
 \begin{array}{ll}
 T\text{ does not halt}:& Q(L_T)=P(L_T)=0,\\
 T\text{ halts}:& Q(L_T)>0\text{ and }P(L_T)>0.
 \end{array}
\end{equation}
The map is computable on exact rational descriptions by
Lemma~\ref{lem:rational-complement}. It proves $\RE$-hardness of both
channel positivity sets. Their membership just established proves
$\RE$-completeness; complementing within the valid-description
domain proves $\coRE$-completeness of the exact-zero sets.

The normalized Choi map is also rational and effective:
\[
 J_L=\frac1{\dim A_L}\sum_{i,j}|i\rangle\langle j|
                      \otimes L(|i\rangle\langle j|).
\]
Set $\omega_T=J_{L_T}$. Theorem~\ref{thm:choi-bridges} converts
\eqref{eq:capacity-dichotomy} into
\[
 T\text{ halts}
 \quad\Longleftrightarrow\quad \Df(\omega_T)>0
 \quad\Longleftrightarrow\quad \Kf(\omega_T)>0.
\]
Thus the same membership and complement arguments prove the
unrestricted state classifications.

Finally, for a prescribed rational $r>0$, fix once and for all
\[
 k_r=\max\{2,\lceil2r\rceil\},\qquad z=2^{k_r}.
\]
Every target has exactly maximally mixed Alice marginal and, by
\eqref{eq:twoway-rate},
$\Kt(\omega_T)\ge\Dt(\omega_T)\ge k_r/2\ge r$.
This is hardness under the joint promise
\eqref{eq:state-promise}; the semidecision procedures still work on
all promised inputs. No decision procedure for membership in the
two-way promise domain is asserted. This completes
Theorem~\ref{thm:classification}.

The resulting distinction is exact zero versus strict positivity in
variable dimensions. Reference transmission, activation and steering
each preserve a finite positive witness, with costs depending on that
witness. Those costs explain why the compiler yields no uniform positive
capacity or one-way distillation gap, and why the entropy-defect
inapproximability theorem of the companion does not transfer to these
rates. Meanwhile every hard Choi state retains the explicit two-way
resource~\eqref{eq:twoway-rate}. The undecidability input throughout is
precisely the complete-order reduction of Theorem~\ref{thm:order-input}.

\appendix
\section{Why complementing reverses complete order}\label{app:duality}
For completeness we explain the purification argument behind
\eqref{eq:complement-order}. Its one input from the companion
paper~\cite[Theorem 3.1]{orderpaper} is the following precisely
stated equivalence: complete relative-entropy order is equivalent to
complete SLD order. The latter compares
\begin{equation}\label{eq:SLD}
 g_\rho(X)=\Tr[X\Omega_\rho^{-1}(X)],
 \qquad \Omega_\rho(H)=\tfrac12(\rho H+H\rho),
\end{equation}
after every finite reference extension, at every faithful state
$\rho$ and traceless Hermitian tangent $X$. In an eigenbasis of a
possibly singular baseline,
\begin{equation}\label{eq:supported-SLD}
 g_\rho(X)=\sum_{i,j:\rho_i+\rho_j>0}
            \frac{2|X_{ij}|^2}{\rho_i+\rho_j},
\end{equation}
provided the kernel-to-kernel block of $X$ vanishes; otherwise the
value is $+\infty$. Cross terms between support and kernel are
retained. All inverses use the effective output support
$\supp\Phi(I)$.

The key identity uses a dual input that is fixed before the channel
is chosen. Let $\rho_{RA}>0$, $\Tr X=0$, set
$H=\Omega_\rho^{-1}(X)$, and choose a purification
$|\psi\rangle_{RAF}$. Define
\[
 \Gamma=\Tr_R\psi,\qquad
 \xi=\frac i2\Tr_R[H\otimes I_F,\psi].
\]
For every channel $\Phi:A\to B$ and genuine complement,
\begin{equation}\label{eq:purification-identity}
 g_{\Phi_R(\rho)}(\Phi_R(X))
 =g_\rho(X)-g_{\Phi_F^c(\Gamma)}(\Phi_F^c(\xi)).
\end{equation}
The same $(\Gamma,\xi)$ works for every $\Phi$. It expresses the
information lost at the receiver as a complementary phase-direction
quantity, rather than comparing unrelated state-dependent purifiers.
This is the purification geometry associated with quantum
information--disturbance identities; related metrological
formulations appear in~\cite{faist}.

Here are the details, including singular environmental states. For
a Stinespring isometry put
\[
 |\Psi\rangle=(I_R\otimes V\otimes I_F)|\psi\rangle,\qquad
 |\dot\Psi\rangle=(I_R\otimes V\otimes I_F)
                      (H\otimes I_F)|\psi\rangle/2.
\]
Then $4\norm{\dot\Psi}^2=g_\rho(X)$ and
$\langle\Psi|\dot\Psi\rangle=0$. For the partition $RB:EF$, set
\[
 A_0=\Tr_{RB}\Psi=\Phi_F^c(\Gamma),\qquad
 B_0=i\Tr_{RB}(|\dot\Psi\rangle\langle\Psi|
              -|\Psi\rangle\langle\dot\Psi|)
      =\Phi_F^c(\xi).
\]
Changing the purification by an environmental unitary leaves the
receiver tangent unchanged. Its least squared speed is
\begin{equation}\label{eq:horizontal-speed}
 g_{\Phi_R(\rho)}(\Phi_R(X))
 =\min_{J=J^*}4\norm{\dot\Psi-i(I\otimes J)\Psi}^2.
\end{equation}
To verify this directly, write a purification as a coefficient
matrix $P$, with $PP^*=\sigma$. A derivative $Q$ has output tangent
$Y$ exactly when $QP^*+PQ^*=Y$. The matrix
$Q_0=\Omega_\sigma^{-1}(Y)P/2$ satisfies this condition and is
real-orthogonal to every $K$ with $KP^*+PK^*=0$. It therefore
minimizes the norm, with $4\norm{Q_0}^2=g_\sigma(Y)$.
In Schmidt coordinates $P=[\sqrt\sigma\ \ 0]$, every such $K$ is
$iPJ$ for some Hermitian $J$, including its unrestricted second
block. This proves~\eqref{eq:horizontal-speed}.

Expanding that minimum gives
$g_\rho(X)+4\Tr(A_0J^2)+4\Tr(B_0J)$. The normal equation is
$\Omega_{A_0}(J)=-B_0/2$. Completing the square proves
\eqref{eq:purification-identity}. The phase path
\[
 \Tr_R(e^{iuH/2}\psi e^{-iuH/2})
\]
is positive for both signs of $u$; its derivative and every channel
output derivative have zero kernel-to-kernel block. Thus the
supported form~\eqref{eq:supported-SLD} applies and is finite.

An SLD comparison at faithful inputs extends to these dual pairs.
Replace them by
$((1-\epsilon)\Gamma+\epsilon I_{AF}/\dim(AF),(1-\epsilon)\xi)$
and let $\epsilon\downarrow0$. The supported spectral formula
converges: denominators involving the support stay positive, and
the vanishing kernel-to-kernel tangent block removes the possible
divergence. Equivalently, in the support/kernel decomposition the
new kernel eigenvalues are of order $\epsilon$, while the
corresponding tangent block is of order $\epsilon$ after
diagonalization, so its contribution vanishes.

Now assume $\Phi\ordS\Psi$. Apply the common identity to
$\Phi^c,\Psi^c$ at the same arbitrary faithful primal input. Their
double complements are $\Phi,\Psi$ up to output isometries, and
the hypothesis compares their common dual pair. Subtracting from
$g_\rho(X)$ gives $\Psi^c\ordS\Phi^c$. Applying this implication
again to the complements gives the converse. The companion's
SLD/relative-entropy equivalence then proves
$\Phi\ordD\Psi\Longleftrightarrow\Psi^c\ordD\Phi^c$.
The full metric equivalence, unlike this short purification
argument, is proved in the companion and is not an assertion
imported from a theorem that establishes only one direction.

\end{document}